\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp constants for randomized matching reconstruction},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C70, 68Q17, 60C05},
  pdfkeywords={matching reconstruction, query complexity, strong converse, transition window, switching method, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bip_r1_dgt}{0}{%
  \ifstrequal{#1}{bip_r1_graphs}{1}{%
  \ifstrequal{#1}{bip_r1_mindrop}{1}{%
  \ifstrequal{#1}{bip_r1_neg}{0}{%
  \ifstrequal{#1}{bip_r1_queries}{1}{%
  \ifstrequal{#1}{bip_r2_dgt}{0}{%
  \ifstrequal{#1}{bip_r2_graphs}{7}{%
  \ifstrequal{#1}{bip_r2_mindrop}{1/2}{%
  \ifstrequal{#1}{bip_r2_neg}{0}{%
  \ifstrequal{#1}{bip_r2_queries}{20}{%
  \ifstrequal{#1}{bip_r3_dgt}{63}{%
  \ifstrequal{#1}{bip_r3_graphs}{247}{%
  \ifstrequal{#1}{bip_r3_mindrop}{0}{%
  \ifstrequal{#1}{bip_r3_neg}{0}{%
  \ifstrequal{#1}{bip_r3_queries}{1368}{%
  \ifstrequal{#1}{bip_r4_dgt}{27{,}664}{%
  \ifstrequal{#1}{bip_r4_graphs}{37{,}823}{%
  \ifstrequal{#1}{bip_r4_mindrop}{-1/2}{%
  \ifstrequal{#1}{bip_r4_neg}{3952}{%
  \ifstrequal{#1}{bip_r4_queries}{342{,}016}{%
  \ifstrequal{#1}{bip_r4_wit_d}{6}{%
  \ifstrequal{#1}{bip_r4_wit_del}{12}{%
  \ifstrequal{#1}{bip_r4_wit_newf}{3/2}{%
  \ifstrequal{#1}{bip_r4_wit_oldf}{1}{%
  \ifstrequal{#1}{dp_bip_n2_an}{5/2}{%
  \ifstrequal{#1}{dp_bip_n3_an}{9/2}{%
  \ifstrequal{#1}{dp_k33_b3}{0.921}{%
  \ifstrequal{#1}{dp_k33_b4}{0.991}{%
  \ifstrequal{#1}{dp_k33_m3}{1}{%
  \ifstrequal{#1}{dp_k33_m4}{3}{%
  \ifstrequal{#1}{dp_k33_m5}{5}{%
  \ifstrequal{#1}{dp_k33_m6}{6}{%
  \ifstrequal{#1}{dp_unr_n2_an}{3}{%
  \ifstrequal{#1}{k44_wit_feas}{1}{%
  \ifstrequal{#1}{k44_wit_hits}{1}{%
  \ifstrequal{#1}{k44_wit_mx}{3}{%
  \ifstrequal{#1}{k44_wit_my}{3}{%
  \ifstrequal{#1}{k44_wit_remdel}{6}{%
  \ifstrequal{#1}{p_c1_n100_an}{2575}{%
  \ifstrequal{#1}{p_c1_n100_cconv}{0.040}{%
  \ifstrequal{#1}{p_c1_n100_rconv}{0.065}{%
  \ifstrequal{#1}{p_c1_n100_std}{167.89}{%
  \ifstrequal{#1}{p_c1_n100_t50}{1287}{%
  \ifstrequal{#1}{p_c1_n100_w}{430}{%
  \ifstrequal{#1}{p_c1_n20_an}{115}{%
  \ifstrequal{#1}{p_c1_n20_cconv}{0.482}{%
  \ifstrequal{#1}{p_c1_n20_rconv}{0.731}{%
  \ifstrequal{#1}{p_c1_n20_std}{15.41}{%
  \ifstrequal{#1}{p_c1_n20_t50}{57}{%
  \ifstrequal{#1}{p_c1_n20_w}{40}{%
  \ifstrequal{#1}{p_c1_n50_an}{662.5}{%
  \ifstrequal{#1}{p_c1_n50_cconv}{0.191}{%
  \ifstrequal{#1}{p_c1_n50_rconv}{0.303}{%
  \ifstrequal{#1}{p_c1_n50_std}{59.77}{%
  \ifstrequal{#1}{p_c1_n50_t50}{331}{%
  \ifstrequal{#1}{p_c1_n50_w}{153}{%
  \ifstrequal{#1}{p_c2_n100_an}{5050}{%
  \ifstrequal{#1}{p_c2_n100_cconv}{1.82 \times 10^{-3}}{%
  \ifstrequal{#1}{p_c2_n100_rconv}{2.97 \times 10^{-3}}{%
  \ifstrequal{#1}{p_c2_n100_std}{333.32}{%
  \ifstrequal{#1}{p_c2_n100_t50}{2525}{%
  \ifstrequal{#1}{p_c2_n100_w}{856}{%
  \ifstrequal{#1}{p_c2_n20_an}{210}{%
  \ifstrequal{#1}{p_c2_n20_cconv}{0.270}{%
  \ifstrequal{#1}{p_c2_n20_rconv}{0.424}{%
  \ifstrequal{#1}{p_c2_n20_std}{29.78}{%
  \ifstrequal{#1}{p_c2_n20_t50}{105}{%
  \ifstrequal{#1}{p_c2_n20_w}{76}{%
  \ifstrequal{#1}{p_c2_n50_an}{1275}{%
  \ifstrequal{#1}{p_c2_n50_cconv}{0.042}{%
  \ifstrequal{#1}{p_c2_n50_rconv}{0.067}{%
  \ifstrequal{#1}{p_c2_n50_std}{117.83}{%
  \ifstrequal{#1}{p_c2_n50_t50}{637}{%
  \ifstrequal{#1}{p_c2_n50_w}{302}{%
  \ifstrequal{#1}{unr_r1_dgt}{0}{%
  \ifstrequal{#1}{unr_r1_graphs}{1}{%
  \ifstrequal{#1}{unr_r1_mindrop}{1}{%
  \ifstrequal{#1}{unr_r1_neg}{0}{%
  \ifstrequal{#1}{unr_r1_queries}{1}{%
  \ifstrequal{#1}{unr_r2_dgt}{6}{%
  \ifstrequal{#1}{unr_r2_graphs}{37}{%
  \ifstrequal{#1}{unr_r2_mindrop}{0}{%
  \ifstrequal{#1}{unr_r2_neg}{0}{%
  \ifstrequal{#1}{unr_r2_queries}{138}{%
  \ifstrequal{#1}{unr_r3_dgt}{22{,}155}{%
  \ifstrequal{#1}{unr_r3_graphs}{24{,}823}{%
  \ifstrequal{#1}{unr_r3_mindrop}{-1}{%
  \ifstrequal{#1}{unr_r3_neg}{4995}{%
  \ifstrequal{#1}{unr_r3_queries}{201{,}780}{%
  \ifstrequal{#1}{unr_r3_wit_d}{8}{%
  \ifstrequal{#1}{unr_r3_wit_del}{12}{%
  \ifstrequal{#1}{unr_r3_wit_newf}{1}{%
  \ifstrequal{#1}{unr_r3_wit_oldf}{0}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bip_r1_dgt}{zero}{%
  \ifstrequal{#1}{bip_r1_graphs}{one}{%
  \ifstrequal{#1}{bip_r1_neg}{zero}{%
  \ifstrequal{#1}{bip_r1_queries}{one}{%
  \ifstrequal{#1}{bip_r2_dgt}{zero}{%
  \ifstrequal{#1}{bip_r2_graphs}{seven}{%
  \ifstrequal{#1}{bip_r2_neg}{zero}{%
  \ifstrequal{#1}{bip_r2_queries}{twenty}{%
  \ifstrequal{#1}{bip_r3_dgt}{sixty-three}{%
  \ifstrequal{#1}{bip_r3_graphs}{two hundred forty-seven}{%
  \ifstrequal{#1}{bip_r3_neg}{zero}{%
  \ifstrequal{#1}{bip_r3_queries}{one thousand three hundred sixty-eight}{%
  \ifstrequal{#1}{bip_r4_dgt}{twenty-seven thousand six hundred sixty-four}{%
  \ifstrequal{#1}{bip_r4_graphs}{thirty-seven thousand eight hundred twenty-three}{%
  \ifstrequal{#1}{bip_r4_neg}{three thousand nine hundred fifty-two}{%
  \ifstrequal{#1}{bip_r4_queries}{three hundred forty-two thousand sixteen}{%
  \ifstrequal{#1}{bip_r4_wit_d}{six}{%
  \ifstrequal{#1}{bip_r4_wit_del}{twelve}{%
  \ifstrequal{#1}{dp_k33_m3}{one}{%
  \ifstrequal{#1}{dp_k33_m4}{three}{%
  \ifstrequal{#1}{dp_k33_m5}{five}{%
  \ifstrequal{#1}{dp_k33_m6}{six}{%
  \ifstrequal{#1}{k44_wit_feas}{one}{%
  \ifstrequal{#1}{k44_wit_hits}{one}{%
  \ifstrequal{#1}{k44_wit_mx}{three}{%
  \ifstrequal{#1}{k44_wit_my}{three}{%
  \ifstrequal{#1}{k44_wit_remdel}{six}{%
  \ifstrequal{#1}{p_c1_n100_an}{two thousand five hundred seventy-five}{%
  \ifstrequal{#1}{p_c1_n100_t50}{one thousand two hundred eighty-seven}{%
  \ifstrequal{#1}{p_c1_n100_w}{four hundred thirty}{%
  \ifstrequal{#1}{p_c1_n20_an}{one hundred fifteen}{%
  \ifstrequal{#1}{p_c1_n20_t50}{fifty-seven}{%
  \ifstrequal{#1}{p_c1_n20_w}{forty}{%
  \ifstrequal{#1}{p_c1_n50_t50}{three hundred thirty-one}{%
  \ifstrequal{#1}{p_c1_n50_w}{one hundred fifty-three}{%
  \ifstrequal{#1}{p_c2_n100_an}{five thousand fifty}{%
  \ifstrequal{#1}{p_c2_n100_t50}{two thousand five hundred twenty-five}{%
  \ifstrequal{#1}{p_c2_n100_w}{eight hundred fifty-six}{%
  \ifstrequal{#1}{p_c2_n20_an}{two hundred ten}{%
  \ifstrequal{#1}{p_c2_n20_t50}{one hundred five}{%
  \ifstrequal{#1}{p_c2_n20_w}{seventy-six}{%
  \ifstrequal{#1}{p_c2_n50_an}{one thousand two hundred seventy-five}{%
  \ifstrequal{#1}{p_c2_n50_t50}{six hundred thirty-seven}{%
  \ifstrequal{#1}{p_c2_n50_w}{three hundred two}{%
  \ifstrequal{#1}{unr_r1_dgt}{zero}{%
  \ifstrequal{#1}{unr_r1_graphs}{one}{%
  \ifstrequal{#1}{unr_r1_neg}{zero}{%
  \ifstrequal{#1}{unr_r1_queries}{one}{%
  \ifstrequal{#1}{unr_r2_dgt}{six}{%
  \ifstrequal{#1}{unr_r2_graphs}{thirty-seven}{%
  \ifstrequal{#1}{unr_r2_neg}{zero}{%
  \ifstrequal{#1}{unr_r2_queries}{one hundred thirty-eight}{%
  \ifstrequal{#1}{unr_r3_dgt}{twenty-two thousand one hundred fifty-five}{%
  \ifstrequal{#1}{unr_r3_graphs}{twenty-four thousand eight hundred twenty-three}{%
  \ifstrequal{#1}{unr_r3_neg}{four thousand nine hundred ninety-five}{%
  \ifstrequal{#1}{unr_r3_queries}{two hundred one thousand seven hundred eighty}{%
  \ifstrequal{#1}{unr_r3_wit_d}{eight}{%
  \ifstrequal{#1}{unr_r3_wit_del}{twelve}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Sharp constants for randomized matching...]{Sharp constants for randomized matching reconstruction}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $9$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/matching-query-complexity-sharp-constants-converse}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Identify a hidden perfect matching on $2n$ vertices ($n\ge1$) via adaptive edge queries, known sides ($c=1$) or unrestricted ($c=2$). Prior work proved randomized $\Theta(n^2)$ (Mande, Sanyal, Zamaraev, 2026), deterministic $\Omega(n^2)$ (Chakrabarti, Chen, 2018), and known-sides clearing mean while asking optimality (Marchal, 2015). We prove sharp constants $\frac{1}{4}n^2$ ($c=1$) and $\frac{1}{2}n^2$ ($c=2$). Set $A_n=n+\frac{c}{4}n(n-1)$. Under query cap $t$ ($t+n<A_n$), uniform reconstruction probability is $\le\exp(-(A_n-t-n)^2/(2nA_n))$; uniform reconstruction $s$ requires $sA_n\le\mathbb{E}[\mathrm{cost}]+n$. For clearing (positively querying each pair), the additive $n$ drops ($t<A_n$, expected cost $\ge sA_n$), fixing worst-input optimum $A_n$ at certainty. Randomized greedy clears and reconstructs every input with probability $1$, mean $A_n$, and sub-Gaussian upper tail. These yield an $O(n^{3/2})$ window upper bound for fixed $s\in(0,1)$, uniform reconstruction $\le e^{-\alpha n}$ ($\alpha>0$, fixed $\varepsilon\in(0,1)$, $t\le(1-\varepsilon)\frac{c}{4}n^2$, large $n$), and worst-input expected cost $s\frac{c}{4}n^2+O(n)$ ($s\in[0,1]$). All nine results are verified in Lean 4. Companion result page: \url{https://mathdiscoveries.org/results/matching-query-complexity-sharp-constants-converse}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Suppose $2n$ labeled vertices ($n \ge 1$) are partitioned into $n$ disjoint pairs forming an unknown perfect matching $M$. An algorithm adaptively queries pairs $(x, y)$ and receives one bit reporting whether $x$ and $y$ are paired in $M$. In the \emph{known-sides} model ($c = 1$), the bipartition $\{0, \dots, n-1\} \cup \{n, \dots, 2n-1\}$ is fixed ($M \subseteq K_{n,n}$). In the \emph{unrestricted} model ($c = 2$), any pairing of the $2n$ vertices is allowed ($M \subseteq K_{2n}$).

Prior work establishes the quadratic asymptotic order. For deterministic pairwise equality queries on $n$ hidden pairs, Chakrabarti and Yining Chen~\cite{chakrabarti2018memory} (Theorem~2) proved an $\Omega(n^2)$ bound of $n(n-1)/2$ non-matching queries. In Section~5 they conjectured that every randomized strategy using such queries must make $\widetilde{\Omega}(n^2)$ of them (the tilde hides polylogarithmic factors), that is, that their Theorem~2 extends to the randomized case. Mande, Sanyal, and Zamaraev~\cite{mande2026matching} (Theorem~1.1, Section~3.2, Theorem~3.4) determined the randomized order for classical edge queries in the known-sides model, proving $\mathsf{D}(\mathcal{M}_n) = n(n-1)/2$ and $\mathsf{R}(\mathcal{M}_n) = \Theta(n^2)$. The same $\Theta(n^2)$ order transfers directly to unrestricted pairings by running on the bipartite subfamily with negative answers on same-side queries and using the $\binom{2n}{2}$ upper bound; quadratic lower bounds in the unrestricted model also appear as the class-size-$2$ specialization of equivalence-class sorting and same-cluster partition learning (Section~\ref{sec:prior-open}). Specifically, Remark~3.5 of~\cite{mande2026matching} combines Yao's minimax principle with a $1$-swap transposition adversary to yield $\frac{1}{12}n(n-1)$ queries at bounded-error success $2/3$. It bounds the number of queries by counting the $1$-swap edges whose two ends are both solved correctly. Each $1$-swap multiplies the underlying permutation's parity by $-1$, so every such edge joins an even matching to an odd one and none lies inside a parity class. For $n \ge 2$ each parity class has uniform mass $1/2$, so at success $s \le 1/2$ the count can be zero and this estimate gives no bound. Nor does it yield the sharp leading constant, a transition window, or an exponential strong converse. We say this of that estimate only, not of every argument that uses $1$-swaps. In the known-sides clearing model ($c = 1$), Marchal~\cite{marchal2015locks} (Section~3, Eq.~(3.5)) earlier studied the one-lock-at-a-time greedy strategy for $N = n$ keys and locks, computed its exact mean $n(n+3)/4$ and variance $n(2n+5)(n-1)/72$, and asked in Section~7 whether such strategies minimize expected trials.

Resolving Marchal's $N = n$ expected-cost optimality question for $c = 1$ (Corollary~\ref{cor:clearing-opt}) and pursuing a self-posed refinement of~\cite{mande2026matching} and~\cite{chakrabarti2018memory} for sharp reconstruction constants, exponential strong converses, transition-window bounds, and unrestricted pairings ($c = 2$), we set
\begin{equation}\label{eq:kr-ar}
  k_r = 1 + c(r - 1), \qquad
  A_r = \sum_{i=1}^{r} \frac{k_i + 1}{2} = r + \frac{c}{4} r(r - 1)
\end{equation}
($r \ge 1$, $A_0 = 0$) and determine the sharp leading thresholds $\frac{1}{4}n^2$ ($c = 1$, three times the Remark~3.5 constant) and $\frac{1}{2}n^2$ ($c = 2$), together with the exact clearing-model optimum $A_n$, an $O(n^{3/2})$ transition-window upper bound, the expected-cost tradeoff $s\frac{c}{4}n^2 + O(n)$, and explicit exponential strong converses for both models. Distinguishing clearing (positively querying every true pair) from perfect reconstruction accounts for the additive $n$ in our reconstruction bounds (Theorems~\ref{thm:recon-lower-tail} and~\ref{thm:recon-expected-lower}), since verifying a guessed matching adds at most $n$ queries. Our $O(n^{3/2})$ window result is an \emph{upper bound only}; whether an adaptive strategy achieves a narrower $o(n^{3/2})$ window remains open (Section~\ref{sec:prior-open}).

Figure~\ref{fig:architecture} summarizes the two-track proof. Every main result (Theorems~\ref{thm:clearing-lower-tail}--\ref{thm:greedy-upper} and Corollaries~\ref{cor:clearing-opt}--\ref{cor:expected-tradeoff}, nine claims total) is proved standalone in Sections~\ref{sec:switch}--\ref{sec:upper} and formalized unconditionally in pure-kernel Lean~4 (Section~\ref{sec:trust-boundary}). First, Section~\ref{sec:defs} defines the models and Section~\ref{sec:main-results} states all nine results. Second, Section~\ref{sec:switch} proves the 4-cycle switch inequality and truncated potential drift. Third, Section~\ref{sec:lower} proves the strong converses and expected-cost lower bounds. Fourth, Section~\ref{sec:upper} proves the greedy upper bound and corollaries. Fifth, Section~\ref{sec:diag} reports diagnostic audits, Section~\ref{sec:trust-boundary} summarizes formal verification, and Section~\ref{sec:prior-open} discusses prior work and an open problem.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
\caption{Two-track proof architecture for the nine main results (Theorems~\ref{thm:clearing-lower-tail}--\ref{thm:greedy-upper} and Corollaries~\ref{cor:clearing-opt}--\ref{cor:expected-tradeoff}). Track~I establishes the 4-cycle switch inequality, truncated potential drift $X = \max(0, \Delta F)$, and strong converses; Track~II constructs randomized greedy and combines both tracks for the sharp constants, clearing optimum, $O(n^{3/2})$ window upper bound, exponential decay, and expected-cost tradeoff. All nine results are verified in pure-kernel Lean~4.}
\label{fig:architecture}
\end{figure}

\subsection{Definitions and Query Model}\label{sec:defs}

Fix $n \ge 1$, vertex set $V = \{0, \dots, 2n - 1\}$, and model $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ with $c = c(m) \in \{1, 2\}$ ($c = 1$ for known sides, $c = 2$ for unrestricted). An ordered pair $(x, y) \in V \times V$ is \emph{allowed} if exactly one of $x, y$ lies in $\{0, \dots, n - 1\}$ ($c = 1$) or if $x \ne y$ ($c = 2$). A \emph{perfect matching} in model $m$ is an involution $M : V \to V$ ($M(M(x)) = x$) with $(x, M(x))$ allowed for all $x \in V$. The finite nonempty family $\mathcal{M}_{m, n}$ of all such matchings has sizes $n!$ ($c = 1$) and $(2n - 1)!!$ ($c = 2$, containing e.g.\ $x \mapsto x + n \bmod 2n$). When $r \ge 1$ pairs remain unmatched, $k_r = 1 + c(r - 1)$ counts the allowed mates of an active vertex ($k_r = r$ for $c = 1$, $k_r = 2r - 1$ for $c = 2$).

An \emph{action} is either $\mathrm{query}(x, y)$ with $(x, y) \in V \times V$ (disallowed or repeated pairs are permitted at unit cost and return \texttt{false} if disallowed) or $\mathrm{halt}(\mathrm{out})$ with $\mathrm{out} \in \mathcal{M}_{m, n} \cup \{\bot\}$. A \emph{deterministic adaptive strategy} is an unrestricted total function $S : \{\texttt{false}, \texttt{true}\}^* \to \mathrm{Action}$. On hidden matching $M$, query $(x, y)$ returns $\mathrm{edgeAnswer}(M, x, y) = \mathbf{1}_{M(x) = y}$. Starting from the empty transcript $h_0 = ()$, if $S(h_j) = \mathrm{halt}(\mathrm{out})$ execution stops after $j$ queries outputting $\mathrm{out}$; otherwise $S(h_j) = \mathrm{query}(x_j, y_j)$ issues the $(j+1)$-st query and sets $h_{j+1} = (h_j, \mathrm{edgeAnswer}(M, x_j, y_j))$. Write $\mathrm{query}_j(S, M) \in (V \times V) \cup \{\text{none}\}$ for step $j$'s query. The \emph{query cost} in $\mathbb{R}_{\ge 0}^\infty = [0, \infty]$ is $\mathrm{cost}(S, M) = \sum_{j=0}^{\infty} \mathbf{1}_{\{\mathrm{query}_j(S, M) \ne \text{none}\}}$ (finite if $S$ halts, $\infty$ if it runs forever). We track two success criteria:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Perfect reconstruction} ($\mathrm{detReconstructs}(S, M)$): $S$ halts in finitely many steps outputting $\mathrm{out} = M$ (guessing with zero queries counts; wrong guesses, $\bot$, and non-halting runs fail).
  \item \emph{Clearing} ($\mathrm{detCleared}(S, M)$): for every $x \in V$, some $j \ge 0$ satisfies $\mathrm{query}_j(S, M) \in \{(x, M(x)), (M(x), x)\}$. Every true pair must receive a positive query; logically inferred pairs never count, and halting is not required.
\end{enumerate}

A \emph{randomized adaptive strategy} $R = (\Omega, \mu, S)$ consists of an arbitrary probability space $(\Omega, \mu)$ and deterministic strategies $\omega \mapsto S_\omega$ such that $\{\omega : S_\omega(h) = a\}$ is measurable for every finite transcript $h$ and action $a$. By finiteness of $V$ and $\mathcal{M}_{m, n}$, clearing, reconstruction, and $\omega \mapsto \mathrm{cost}(S_\omega, M)$ are measurable. For $M \in \mathcal{M}_{m, n}$ and real $x \ge 0$, set
\begin{align*}
  p_{\mathrm{rec}}(R, M) &= \mu\{\omega : \mathrm{detReconstructs}(S_\omega, M)\}, \\
  p_{\mathrm{clr}}(R, M) &= \mu\{\omega : \mathrm{detCleared}(S_\omega, M)\}, \\
  E(R, M) &= \int_{\Omega} \mathrm{cost}(S_\omega, M)\,d\mu(\omega) \in \mathbb{R}_{\ge 0}^\infty, \\
  q_{\mathrm{exc}}(R, M, x) &= \mu\{\omega : \mathrm{cost}(S_\omega, M) > x\}
\end{align*}
(strict inequality excludes ties and includes $\infty$). Let $\bar{p}_{\mathrm{rec}}(R)$, $\bar{p}_{\mathrm{clr}}(R)$, and $\bar{E}(R)$ denote their uniform averages over $M \in \mathcal{M}_{m, n}$. Strategy $R$ has worst-case query cap $t \in \mathbb{N}$ when $\mathrm{cost}(S_\omega, M) \le t$ for all $\omega \in \Omega$ and $M \in \mathcal{M}_{m, n}$.

\subsection{Main Results}\label{sec:main-results}

\begin{highlightbox}
\begin{theorem}[Clearing-Model Exponential Strong Converse]\label{thm:clearing-lower-tail}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$, $n \ge 1$, and $t \in \mathbb{N}$ satisfy $t < A_n$. For every randomized adaptive strategy $R$ satisfying $\mathrm{cost}(S_\omega, M) \le t$ for all $\omega$ and $M$,
  \[
    \bar{p}_{\mathrm{clr}}(R) \le \exp\!\left(-\frac{(A_n - t)^2}{2n A_n}\right).
  \]
\end{theorem}

\begin{theorem}[Clearing-Model Expected-Cost Lower Bound]\label{thm:clearing-expected-lower}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and $n \ge 1$. Every randomized adaptive strategy $R$ satisfies
  \[
    \bar{p}_{\mathrm{clr}}(R) \cdot A_n \le \bar{E}(R) \qquad \text{in } \mathbb{R}_{\ge 0}^\infty.
  \]
\end{theorem}

\begin{theorem}[Reconstruction-Model Exponential Strong Converse]\label{thm:recon-lower-tail}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$, $n \ge 1$, and $t \in \mathbb{N}$ satisfy $t + n < A_n$. For every randomized adaptive strategy $R$ satisfying $\mathrm{cost}(S_\omega, M) \le t$ for all $\omega$ and $M$,
  \[
    \bar{p}_{\mathrm{rec}}(R) \le \exp\!\left(-\frac{(A_n - t - n)^2}{2n A_n}\right).
  \]
\end{theorem}

\begin{theorem}[Reconstruction-Model Expected-Cost Lower Bound]\label{thm:recon-expected-lower}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and $n \ge 1$. Every randomized adaptive strategy $R$ satisfies
  \[
    \bar{p}_{\mathrm{rec}}(R) \cdot A_n \le \bar{E}(R) + n \qquad \text{in } \mathbb{R}_{\ge 0}^\infty.
  \]
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Matching Randomized Greedy Upper Bound]\label{thm:greedy-upper}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and $n \ge 1$. There exists a randomized adaptive strategy $R_{\mathrm{gr}}$ such that for every matching $M \in \mathcal{M}_{m, n}$:
  \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
    \item $p_{\mathrm{clr}}(R_{\mathrm{gr}}, M) = 1$ and $p_{\mathrm{rec}}(R_{\mathrm{gr}}, M) = 1$;
    \item $E(R_{\mathrm{gr}}, M) = A_n$;
    \item for every real $u \ge 0$,
      \begin{align*}
        q_{\mathrm{exc}}(R_{\mathrm{gr}}, M, A_n + u)
          &\le \exp\!\left(-\frac{u^2}{2n A_n}\right) \\
          &\le \exp\!\left(-\frac{u^2}{2n(A_n + u)}\right).
      \end{align*}
  \end{enumerate}
\end{theorem}

\begin{corollary}[Exact Clearing-Model Optimum at Success $1$]\label{cor:clearing-opt}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and $n \ge 1$. Every randomized strategy $R$ clearing every input with probability $1$ incurs $E(R, M) \ge A_n$ on at least one input $M \in \mathcal{M}_{m, n}$, and there exists a randomized strategy clearing every input with probability $1$ and exact expected cost $E(R, M) = A_n$ on every $M \in \mathcal{M}_{m, n}$.
\end{corollary}
\end{highlightbox}

\begin{highlightbox}
\begin{corollary}[Sharp Leading Constants and $O(n^{3/2})$ Transition-Window Upper Bound]\label{cor:cap-window}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and fix $s \in (0, 1)$. There exists a constant $C > 0$ depending only on $s$ such that for every $n \ge 1$:
  \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
    \item every randomized strategy $R$ with worst-case query cap $t$ achieving $p_{\mathrm{rec}}(R, M) \ge s$ for all $M$ satisfies $t \ge \frac{c}{4} n^2 - C n^{3/2}$;
    \item there exists a randomized strategy $R$ with worst-case query cap $t \le \frac{c}{4} n^2 + C n^{3/2}$ achieving both $p_{\mathrm{rec}}(R, M) \ge s$ and $p_{\mathrm{clr}}(R, M) \ge s$ for all $M$.
  \end{enumerate}
\end{corollary}

\begin{corollary}[Exponential Decay Below Leading Constant]\label{cor:exp-decay}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$ and fix $\varepsilon \in (0, 1)$. There exist $\alpha > 0$ and $N_0 \ge 1$ such that for all $n \ge N_0$, every cap $t \le (1 - \varepsilon)\frac{c}{4} n^2$, and every randomized strategy $R$ with worst-case query cap $t$,
  \[
    \bar{p}_{\mathrm{rec}}(R) \le \exp(-\alpha n).
  \]
\end{corollary}

\begin{corollary}[Worst-Input Expected-Cost Tradeoff]\label{cor:expected-tradeoff}
  Let $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$, $s \in [0, 1]$, and $n \ge 1$. Every randomized strategy $R$ with $p_{\mathrm{rec}}(R, M) \ge s$ for all $M$ admits some $M \in \mathcal{M}_{m, n}$ satisfying both $s A_n \le E(R, M) + n$ and $s\frac{c}{4} n^2 \le E(R, M) + n$. Conversely, there exists a randomized strategy $R$ achieving $p_{\mathrm{rec}}(R, M) \ge s$ and $E(R, M) = s A_n \le s\frac{c}{4} n^2 + n$ on every $M \in \mathcal{M}_{m, n}$.
\end{corollary}
\end{highlightbox}

\section{Residual-Graph Switching and Truncated Potential Drift}\label{sec:switch}

Fix $m \in \{\mathrm{knownSides}, \mathrm{unrestricted}\}$, $n \ge 1$, and a deterministic adaptive strategy $S$. Because a randomized strategy's coin $\omega$ is independent of the uniform hidden matching $M \in \mathcal{M}_{m, n}$, conditioning on $\omega$ reduces all lower bounds to deterministic strategies.

\subsection{The Residual Graph and Conditional Uniformity}\label{sec:residual}

To each running transcript $h = (b_0, \dots, b_{j-1})$ of $S$, associate the deterministic \emph{residual state} $(P_h, V_h, E_{\mathrm{del}}(h))$ initialized at $P_{()} = \emptyset$, $V_{()} = V$, $E_{\mathrm{del}}(()) = \emptyset$ and updated on each query $(x_i, y_i)$:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Redundant query} (disallowed, touching $V \setminus V_h$, or repeating $\{x_i, y_i\} \in E_{\mathrm{del}}(h)$): leave $(P_h, V_h, E_{\mathrm{del}}(h))$ unchanged.
  \item \emph{Fresh allowed query} ($\{x_i, y_i\} \subseteq V_h$ allowed, $\{x_i, y_i\} \notin E_{\mathrm{del}}(h)$): on a \texttt{false} answer (\emph{miss}), add $\{x_i, y_i\}$ to $E_{\mathrm{del}}(h)$; on a \texttt{true} answer (\emph{hit}), add $\{x_i, y_i\}$ to $P_h$, delete $x_i, y_i$ from $V_h$, and remove all edges incident to $x_i$ or $y_i$ from $E_{\mathrm{del}}(h)$.
\end{itemize}
Vertices leave $V_h$ only upon hits and edges enter $E_{\mathrm{del}}(h)$ only upon actual misses; logically forced edges stay in the residual graph until queried. Put $r = |V_h|/2 \in \{0, \dots, n\}$, let $G_h$ be the residual graph on $V_h$ of all allowed pairs outside $E_{\mathrm{del}}(h)$, and let $\mathcal{F}_h \subseteq \mathcal{M}_{m, n}$ be the fiber of matchings reaching $h$.

\paragraph{Conditional uniformity on the residual graph.}
By induction on $j = |h|$, for every running transcript $h$ with $\mathcal{F}_h \ne \emptyset$, a matching $M \in \mathcal{M}_{m, n}$ lies in $\mathcal{F}_h$ if and only if $M$ contains $P_h$ and restricts on $V_h$ to a perfect matching of $G_h$. For $j = 0$, $G_{()}$ is the full allowed graph and $\mathcal{F}_{()} = \mathcal{M}_{m, n}$. Given the claim at $h$ with next query $S(h) = \mathrm{query}(x, y)$ and answer $b$, yielding $h' = (h, b)$: if $(x, y)$ is redundant, then $\mathrm{edgeAnswer}(M, x, y)$ is constant on $\mathcal{F}_h$ (always \texttt{false} if disallowed or in $E_{\mathrm{del}}(h)$, and $\mathbf{1}_{\{x, y\} \in P_h}$ if $x$ or $y$ lies outside $V_h$), so $\mathcal{F}_{h'} \ne \emptyset$ implies $\mathcal{F}_{h'} = \mathcal{F}_h$ with unchanged residual state. If $(x, y)$ is fresh and allowed, then $b = \texttt{false}$ restricts $\mathcal{F}_h$ to matchings avoiding $\{x, y\}$ (perfect matchings of $G_{h'} = G_h \setminus \{xy\}$), while $b = \texttt{true}$ restricts $\mathcal{F}_h$ to matchings containing $\{x, y\}$ (equivalently, containing $P_{h'} = P_h \cup \{\{x, y\}\}$ and matching $V_{h'} = V_h \setminus \{x, y\}$ in the induced subgraph $G_{h'}$). Because every perfect matching of $G_h$ extends uniquely to $\mathcal{F}_h$ via $P_h$, conditioning uniform $M$ on $\mathcal{F}_h$ induces the uniform law on perfect matchings of $G_h$.

\subsection{The Four-Cycle Switch Inequality}\label{sec:switch-lemma}

Let $h$ be a running state with $\mathcal{F}_h \ne \emptyset$, $r \ge 1$, and fresh allowed query $S(h) = \mathrm{query}(x, y)$ in $G_h$. Let $m_x, m_y$ count the edges of $E_{\mathrm{del}}(h)$ incident to $x, y$, set $D = m_x + m_y$, put $\mathcal{H} = \{M \in \mathcal{F}_h : M(x) = y\}$, and write $p = |\mathcal{H}| / |\mathcal{F}_h|$. We prove
\begin{equation}\label{eq:switch}
  p(k_r - D) \le 1
\end{equation}
for both $c \in \{1, 2\}$. If $D \ge k_r - 1$, then $k_r - D \le 1$ and $p \in [0, 1]$ give~\eqref{eq:switch} immediately. Assume $D \le k_r - 2$. Let $Z_x = \{z \in V_h \setminus \{y\} : (x, z) \text{ allowed}\}$ and $Z_y = \{w \in V_h \setminus \{x\} : (y, w) \text{ allowed}\}$, so $|Z_x| = |Z_y| = k_r - 1$ ($r - 1$ for $c = 1$; $2r - 2$ for $c = 2$).

For any hit matching $M \in \mathcal{H}$, since $M$ restricts to an involution of $V_h$ with allowed pairs and $M(x) = y$, $z \mapsto w = M(z)$ maps $Z_x$ bijectively onto $Z_y$ (swapping sides for $c = 1$, and mapping $V_h \setminus \{x, y\}$ to itself for $c = 2$). Call $(M, z)$ \emph{valid} if $\{x, z\}, \{y, w\} \notin E_{\mathrm{del}}(h)$. Because $\{x, y\} \notin E_{\mathrm{del}}(h)$, the $m_x$ deleted edges at $x$ exclude $m_x$ choices of $z \in Z_x$, and via the bijection $z \mapsto M(z)$ the $m_y$ deleted edges at $y$ exclude $m_y$ choices, leaving at least $k_r - 1 - D$ valid pairs $(M, z)$ per $M \in \mathcal{H}$. For each valid $(M, z)$ with $w = M(z)$, define $M' = \Phi(M, z)$ by swapping $xy, zw$ to $xz, yw$ (Figure~\ref{fig:mechanism}a). Since $x, y, z, w$ are distinct and $xz, yw$ are allowed edges outside $E_{\mathrm{del}}(h)$, Section~\ref{sec:residual} gives $M' \in \mathcal{F}_h \setminus \mathcal{H}$. Moreover, $\Phi$ is injective in both models: $M'$ uniquely determines $z = M'(x)$ and $w = M'(y)$ (distinguishing $z$ from $w$ even for $c = 2$), and swapping $xz, yw$ back recovers $M$. Thus $|\mathcal{H}|(k_r - 1 - D) \le |\mathcal{F}_h \setminus \mathcal{H}| = |\mathcal{F}_h| - |\mathcal{H}|$; adding $|\mathcal{H}|$ and dividing by $|\mathcal{F}_h| > 0$ yields~\eqref{eq:switch}. (If $xy$ is logically forced so $p = 1$, then $|\mathcal{F}_h \setminus \mathcal{H}| = 0$, forcing $D \ge k_r - 1$ automatically.)

\subsection{Potential Drop Identity and Truncated One-Step Drift}\label{sec:drift}

At running state $h$ with active pairs $r = |V_h|/2$ and deleted active edges $d = |E_{\mathrm{del}}(h)|$, define the residual potential
\begin{equation}\label{eq:potential}
  F(h) = A_r - \frac{d}{2} = r + \frac{c}{4} r(r - 1) - \frac{d}{2},
\end{equation}
so $F(()) = A_n$ initially and $F = 0$ once all $n$ pairs are cleared. For fixed $S$ and $M$, let $F_j$ be the potential after $j$ queries (frozen after halting) and set the \emph{truncated positive drop}
\begin{equation}\label{eq:trunc-drop}
  X_j = \max(0, F_j - F_{j+1}).
\end{equation}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/switching_potential_mechanism.png}
\caption{Residual-graph potential mechanism. (a) Four-cycle switch injection $\Phi(M, z) = M'$ replacing $xy, zw$ by $xz, yw$, giving $p(k_r - D) \le 1$. (b) Raw hit drop $\Delta F = (k_r + 1 - D)/2$ (dotted) versus truncated increment $X = \max(0, \Delta F)$ (solid) on $K_{4,4}$ ($k_4 = 4$) and $K_6$ ($k_3 = 5$). Exhaustive audits show raw drops turn negative (\val{bip_r4_neg} hits on $K_{4,4}$ down to $\val{bip_r4_mindrop}$; \val{unr_r3_neg} hits on $K_6$ down to $\val{unr_r3_mindrop}$), while truncation zeroes hits for $D > k_r$ and preserves $\mathbb{E}[X \mid \mathcal{F}] \le 1$.}
\label{fig:mechanism}
\end{figure}

Four properties of $(X_j)_{j \ge 0}$ drive Section~\ref{sec:lower}:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
  \item \emph{Exact drops.} On a redundant or post-halt step, $F_j - F_{j+1} = X_j = 0$. On a fresh allowed query $xy$ with missing-degree sum $D = m_x + m_y$, a miss raises $d$ by $1$ (drop $1/2$), while a hit lowers $r$ to $r - 1$ and removes the disjoint deleted edges at $x$ and $y$ ($d \mapsto d - D$), yielding
    \begin{equation}\label{eq:hit-drop}
      F_j - F_{j+1} = (A_r - A_{r-1}) - \frac{D}{2} = \frac{k_r + 1 - D}{2}.
    \end{equation}
  \item \emph{Uniform step bound $0 \le X_j \le n$.} Nonnegativity is immediate; on misses $X_j = 1/2 \le n$, and on hits $1 \le r \le n$ implies $(k_r + 1 - D)/2 \le (1 + c(n - 1) + 1)/2 \le n$.
  \item \emph{Conditional drift ceiling.} For every running transcript $h$ of length $j$ with $\mathcal{F}_h \ne \emptyset$,
    \begin{equation}\label{eq:drift}
      \mathbb{E}\bigl[X_j \mid M \in \mathcal{F}_h\bigr] \le 1.
    \end{equation}
    Redundant queries give $X_j = 0 \le 1$. On a fresh allowed edge with hit probability $p$: if $D \le k_r$, then $(k_r + 1 - D)/2 \ge 1/2 > 0$, so~\eqref{eq:switch} gives $\mathbb{E}[X_j \mid \mathcal{F}_h] = (1 - p)/2 + p(k_r + 1 - D)/2 = (1 + p(k_r - D))/2 \le 1$; if $D > k_r$, then $X_j = 0$ on hits and $1/2$ on misses, giving $\mathbb{E}[X_j \mid \mathcal{F}_h] = (1 - p)/2 \le 1/2 \le 1$.
  \item \emph{Telescoping.} Since $X_j \ge F_j - F_{j+1}$, summing gives $\sum_{j=0}^{K-1} X_j \ge A_n - F_K$. Whenever $\mathrm{detCleared}(S, M)$ holds, $F_K = 0$ for some finite $K$, whence
    \begin{equation}\label{eq:telescope}
      \sum_{j=0}^{\infty} X_j \ge \sum_{j=0}^{K-1} X_j \ge A_n.
    \end{equation}
\end{enumerate}

Truncation serves the argument of Section~\ref{sec:lower}, which sums nonnegative increments and bounds $e^{\lambda y}$ by its chord on $[0, 1]$ at $y = X_j/n$; we do not claim that the bounds themselves need it. The raw drop does not qualify, because hits with $D \ge k_r + 2$ strictly \emph{increase} $F$ ($\Delta F < 0$, Figure~\ref{fig:mechanism}b). On $K_{4,4}$ ($c = 1, r = 4, k_4 = 4, A_4 = 7$), delete all $d = \val{bip_r4_wit_del}$ edges outside $\{(0, 7), (1, 6), (2, 5), (3, 4)\}$ to leave a unique matching ($|\mathcal{F}_h| = \val{k44_wit_feas}$). Querying $(0, 7)$ hits with $p = \val{k44_wit_hits}/\val{k44_wit_feas} = 1$, has $m_0 = \val{k44_wit_mx}$ and $m_7 = \val{k44_wit_my}$ ($D = \val{bip_r4_wit_d} > k_4$), and leaves $\val{k44_wit_remdel}$ deleted edges on $K_{3,3}$ ($A_3 = \val{dp_bip_n3_an}$). Thus $F$ jumps from $\val{bip_r4_wit_oldf}$ to $\val{bip_r4_wit_newf}$ ($\Delta F = \val{bip_r4_mindrop} < 0$). Likewise, on $K_6$ ($c = 2, r = 3, k_3 = 5$), $d = \val{unr_r3_wit_del}$ deletions give $D = \val{unr_r3_wit_d}$ and jump $F$ from $\val{unr_r3_wit_oldf}$ to $\val{unr_r3_wit_newf}$ ($\Delta F = \val{unr_r3_mindrop}$). Truncating $X = \max(0, \Delta F)$ preserves~\eqref{eq:telescope}, zeroes hits for $D > k_r$ (giving $\mathbb{E}[X_j \mid \mathcal{F}_h] = 0$ on the $K_{4,4}$ witness), and maintains~\eqref{eq:drift} uniformly.

\section{Lower Bounds and Exponential Strong Converses}\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:clearing-expected-lower}]
  Fix deterministic $S$ and uniform $M \in \mathcal{M}_{m, n}$. Put $I_j(M) = \mathbf{1}_{\{\mathrm{query}_j(S, M) \ne \text{none}\}}$. Partitioning $\{I_j = 1\}$ by running transcripts $h$ of length $j$ with $\mathcal{F}_h \ne \emptyset$ and applying~\eqref{eq:drift} (with $X_j = 0$ when $I_j = 0$) gives
  \[
    \mathbb{E}_M[X_j] = \sum_{|h| = j,\; S(h) \text{ queries}} \Pr_M[M \in \mathcal{F}_h]\,\mathbb{E}[X_j \mid \mathcal{F}_h] \le \mathbb{E}_M[I_j].
  \]
  Summing over $j \ge 0$ in $\mathbb{R}_{\ge 0}^\infty$ and exchanging the finite average over $\mathcal{M}_{m, n}$ with the nonnegative sum (Tonelli) yields $\mathbb{E}_M[\sum_{j=0}^{\infty} X_j] \le \mathbb{E}_M[\mathrm{cost}(S, M)]$. By~\eqref{eq:telescope}, $\sum_{j=0}^{\infty} X_j \ge A_n \cdot \mathbf{1}_{\mathrm{detCleared}(S, M)}$, so $A_n \Pr_M[\mathrm{detCleared}(S, M)] \le \mathbb{E}_M[\mathrm{cost}(S, M)]$. Integrating over $\omega \sim \mu$ via Tonelli proves $\bar{p}_{\mathrm{clr}}(R) \cdot A_n \le \bar{E}(R)$ in $\mathbb{R}_{\ge 0}^\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clearing-lower-tail}]
  Fix deterministic $S$ with $\mathrm{cost}(S, M) \le t < A_n$ for all $M$. If $t = 0$, no pair is queried while $n \ge 1$, so $\Pr_M[\mathrm{detCleared}(S, M)] = 0 \le \exp(-A_n/(2n))$. Assume $0 < t < A_n$ and fix $\lambda > 0$. Set $Y_j = X_j / n \in [0, 1]$ ($0 \le j < t$). Convexity of $y \mapsto e^{\lambda y}$ on $[0, 1]$ gives $e^{\lambda y} \le 1 + (e^\lambda - 1)y$. Conditioning on the length-$j$ transcript $\mathcal{H}_j$ (with $X_j = 0$ on a halted run) and applying~\eqref{eq:drift} with $1 + z \le e^z$ yields
  \[
    \mathbb{E}[e^{\lambda Y_j} \mid \mathcal{H}_j] \le 1 + \frac{e^\lambda - 1}{n} \le \exp\!\left(\frac{e^\lambda - 1}{n}\right).
  \]
  Iterating the tower property for $j = t - 1, \dots, 0$ gives $\mathbb{E}_M[\exp((\lambda/n)\sum_{j=0}^{t-1} X_j)] \le \exp(t(e^\lambda - 1)/n)$. Because $\mathrm{cost}(S, M) \le t$, we have $X_j = 0$ for $j \ge t$, so clearing implies $\sum_{j=0}^{t-1} X_j \ge A_n$ by~\eqref{eq:telescope}. Markov's inequality at $\exp(\lambda A_n / n)$ gives $\Pr_M[\mathrm{detCleared}(S, M)] \le \exp((t(e^\lambda - 1) - \lambda A_n)/n)$. Taking $v = t/A_n \in (0, 1)$ and $\lambda = -\ln v > 0$ gives
  \begin{align*}
    t(e^\lambda - 1) - \lambda A_n
      &= -A_n \int_{v}^{1}\!\left(\frac{1}{w} - 1\right) dw \\
      &\le -A_n \int_{v}^{1} (1 - w)\,dw
      = -\frac{(A_n - t)^2}{2 A_n},
  \end{align*}
  using $\frac{1}{w} - 1 = \frac{1 - w}{w} \ge 1 - w$ on $(0, 1]$. Thus $\Pr_M[\mathrm{detCleared}(S, M)] \le \exp(-(A_n - t)^2 / (2n A_n))$; integrating over $\omega \sim \mu$ completes the proof.
\end{proof}

\paragraph{Remark (Exact rate function versus quadratic relaxation).}
Before applying $\frac{1}{w} - 1 \ge 1 - w$, the proof gives the sharper Poisson-type bound $\bar{p}_{\mathrm{clr}}(R) \le \exp(-(A_n/n)(-\ln v - 1 + v))$ ($v = t/A_n$). With $\delta = 1 - v$, $-\ln(1 - \delta) - \delta = \frac{\delta^2}{2} + \frac{\delta^3}{3} + \cdots$, so the quadratic exponent $(A_n - t)^2 / (2n A_n)$ is asymptotic to the exponent of this Poisson-type bound in the moderate-deviation regime $\delta = o(1)$ and strictly smaller at $\delta = \Theta(1)$ (e.g.\ $\ln 2 - \frac{1}{2} > \frac{1}{8}$ at $v = 1/2$), aligning directly with Theorem~\ref{thm:greedy-upper}'s denominator $2n A_n$.

\begin{proof}[Proof of Theorems~\ref{thm:recon-lower-tail} and~\ref{thm:recon-expected-lower}]
  For each $\widehat{M} \in \mathcal{M}_{m, n}$, order its $n$ pairs canonically as $(a_1(\widehat{M}), b_1(\widehat{M})), \dots, (a_n(\widehat{M}), b_n(\widehat{M}))$ ($a_i < b_i$). Given deterministic $S$, define $\widetilde{S}$ to simulate $S$ until $S$ first halts on prefix $h_0$ with $\mathrm{halt}(\mathrm{out})$: if $\mathrm{out} = \bot$, halt immediately with $\bot$; if $\mathrm{out} = \widehat{M} \in \mathcal{M}_{m, n}$, append up to $n$ verification queries $(a_i(\widehat{M}), b_i(\widehat{M}))$, halting with $\bot$ on the first \texttt{false} and with $\widehat{M}$ once all $n$ return \texttt{true}. Then $\mathrm{cost}(\widetilde{S}, M) \le \mathrm{cost}(S, M) + n$ in $\mathbb{R}_{\ge 0}^\infty$, and $\mathrm{detReconstructs}(S, M)$ implies $\mathrm{detCleared}(\widetilde{S}, M)$. For randomized $R = (\Omega, \mu, S)$, put $\widetilde{R} = (\Omega, \mu, \widetilde{S})$. For any fixed transcript $h$ and action $a$, $\{\omega : \widetilde{S}_\omega(h) = a\}$ is a finite Boolean combination of action fibers along prefixes of $h$, hence measurable. Thus $\bar{p}_{\mathrm{rec}}(R) \le \bar{p}_{\mathrm{clr}}(\widetilde{R})$ and $\bar{E}(\widetilde{R}) \le \bar{E}(R) + n$. Applying Theorem~\ref{thm:clearing-lower-tail} (under cap $t + n < A_n$) and Theorem~\ref{thm:clearing-expected-lower} to $\widetilde{R}$ proves Theorems~\ref{thm:recon-lower-tail} and~\ref{thm:recon-expected-lower}.
\end{proof}

\section{Matching Randomized Greedy Algorithm and Corollaries}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:greedy-upper}]
  Let $\Omega = \prod_{r=1}^{n} \mathfrak{S}_{k_r}$ with uniform measure $\mu$. For $\omega = (\pi_n, \dots, \pi_1) \in \Omega$, define $S_\omega$ in $n$ stages ($r = n, \dots, 1$): at stage $r$, pick the smallest remaining active vertex $x_r \in V$ ($x_r \in \{0, \dots, n - 1\}$ for $c = 1$), list its $k_r$ remaining active allowed mates $y_0 < \dots < y_{k_r - 1}$, and query $(x_r, y_{\pi_r(0)}), (x_r, y_{\pi_r(1)}), \dots$ until the first hit $(x_r, y_{\pi_r(q - 1)})$; remove both endpoints and continue to $r - 1$, halting after $r = 1$ with the discovered matching. Finiteness of $\Omega$ ensures measurability.

  Fix any $M \in \mathcal{M}_{m, n}$. By downward induction on $r$, the active vertex set entering stage $r$ depends only on $M$ (independent of $\pi_n, \dots, \pi_{r+1}$), and every stage hits $M(x_r)$ within at most $k_r$ queries. Thus $p_{\mathrm{clr}}(R_{\mathrm{gr}}, M) = p_{\mathrm{rec}}(R_{\mathrm{gr}}, M) = 1$, and the stage query counts $U_1, \dots, U_n$ are independent with $U_r \sim \mathrm{Unif}\{1, \dots, k_r\}$. Hence $Q = \sum_{r=1}^n U_r$ has mean $E(R_{\mathrm{gr}}, M) = \sum_{r=1}^n (k_r + 1)/2 = A_n$.

  For the upper tail, fix $u > 0$ (the case $u = 0$ is trivial) and $\lambda > 0$. Put $\mu_r = (k_r + 1)/2$ and $L_r = (k_r - 1)/2$. Symmetry of $U_r - \mu_r$ on $[-L_r, L_r]$, convexity of $\cosh$, and $(2j)! \ge 2^j j!$ give
  \begin{align*}
    \mathbb{E}[e^{\lambda(U_r - \mu_r)}]
      &= \mathbb{E}[\cosh(\lambda(U_r - \mu_r))] \\
      &\le \cosh(\lambda L_r)
      \le \exp\!\left(\frac{\lambda^2 (k_r - 1)^2}{8}\right).
  \end{align*}
  Since $0 \le k_r - 1 = c(r - 1) < 2n$ and $k_r - 1 < k_r + 1$, we have $\frac{(k_r - 1)^2}{8} \le \frac{n}{2} \cdot \frac{k_r + 1}{2}$. Independence yields $\mathbb{E}[e^{\lambda(Q - A_n)}] \le \exp(\lambda^2 n A_n / 2)$. Markov's inequality at $\lambda = u / (n A_n) > 0$ gives
  \begin{align*}
    q_{\mathrm{exc}}(R_{\mathrm{gr}}, M, A_n + u)
      &\le e^{-\lambda u} \mathbb{E}[e^{\lambda(Q - A_n)}] \\
      &\le \exp\!\left(-\frac{u^2}{2n A_n}\right) \\
      &\le \exp\!\left(-\frac{u^2}{2n(A_n + u)}\right). \qedhere
  \end{align*}
\end{proof}

\paragraph{Remark (Variance proxy, exact greedy variance, and Marchal's locks-and-keys strategy).}
Independent $U_r \sim \mathrm{Unif}\{1, \dots, k_r\}$ have exact variance $\operatorname{Var}(Q_{\mathrm{gr}}) = \sum_{r=1}^n (k_r^2 - 1)/12 = \frac{c^2}{36} n^3 + O(n^2)$. For $c = 1$ (equal locks and keys, $N = n$), the one-lock-at-a-time strategy, its independent uniform stage counts, its exact mean $A_n = n(n+3)/4$, and its exact variance $n(2n+5)(n-1)/72$ are due to Marchal~\cite{marchal2015locks} (Section~3, Eqs.~(3.2) and~(3.5)), who proved no tail bound, lower bound, or $c = 2$ analogue. Replacing uniform $U_r - \mu_r$ by endpoint Rademacher $\pm L_r$ multiplies the leading cubic coefficient of the variance proxy by $3$ (to $\sum \frac{(k_r - 1)^2}{4} = \frac{c^2}{12} n^3 + O(n^2)$), and the uniform envelope $\frac{(k_r - 1)^2}{4} \le \frac{n(k_r + 1)}{2}$ multiplies that coefficient by another $3/c$ ($9/c$ in all) to reach $n A_n = \frac{c}{4} n^3 + O(n^2)$ (these are ratios of leading coefficients, not of the values at a given $n$), matching Theorem~\ref{thm:clearing-lower-tail}'s denominator $2n A_n$.

For every $n \ge 1$ and $c \in \{1, 2\}$, $1 - \frac{c}{4} \in \{\frac{3}{4}, \frac{1}{2}\}$ gives
\begin{equation}\label{eq:an-bounds}
  A_n = \frac{c}{4} n^2 + \left(1 - \frac{c}{4}\right) n, \qquad \frac{c}{4} n^2 \le A_n \le n^2.
\end{equation}

\begin{proof}[Proof of Corollary~\ref{cor:clearing-opt}]
  If $p_{\mathrm{clr}}(R, M) = 1$ for all $M$, then $\bar{p}_{\mathrm{clr}}(R) = 1$, so Theorem~\ref{thm:clearing-expected-lower} gives $\bar{E}(R) \ge A_n$; hence some $M \in \mathcal{M}_{m, n}$ satisfies $E(R, M) \ge A_n$. Conversely, $R_{\mathrm{gr}}$ of Theorem~\ref{thm:greedy-upper} attains $p_{\mathrm{clr}} = 1$ and $E = A_n$ on every $M$.
\end{proof}
For $c = 1$, Theorem~\ref{thm:clearing-expected-lower} at success $1$, which bounds the uniform mean, and Corollary~\ref{cor:clearing-opt} answer the $N = n$ expected-cost optimality question posed by Marchal~\cite{marchal2015locks} (Section~7).

\begin{proof}[Proof of Corollary~\ref{cor:cap-window}]
  Fix $s \in (0, 1)$ and set $C = 2 + \sqrt{2 \ln(1/s)} + \sqrt{2 \ln(1/(1 - s))} > 0$. For the lower bound, let $R$ have cap $t$ and $p_{\mathrm{rec}}(R, M) \ge s$ for all $M$ (so $\bar{p}_{\mathrm{rec}}(R) \ge s$). If $t + n \ge A_n$, then~\eqref{eq:an-bounds} gives $t \ge \frac{c}{4} n^2 - n^{3/2} \ge \frac{c}{4} n^2 - C n^{3/2}$. If $t + n < A_n$, Theorem~\ref{thm:recon-lower-tail} and $A_n \le n^2$ give $A_n - t - n \le \sqrt{2n A_n \ln(1/s)} \le \sqrt{2 \ln(1/s)}\, n^{3/2}$, whence $t \ge \frac{c}{4} n^2 - (1 + \sqrt{2 \ln(1/s)}) n^{3/2} \ge \frac{c}{4} n^2 - C n^{3/2}$.

  For the upper bound, set $u = \sqrt{2n A_n \ln(1/(1 - s))} > 0$, $t = \lceil A_n + u \rceil$, and let $R_{\mathrm{gr}}^{(t)}$ run $R_{\mathrm{gr}}$ but halt with $\bot$ instead of making query number $t + 1$. By Theorem~\ref{thm:greedy-upper}(3), for every $M \in \mathcal{M}_{m, n}$,
  \begin{align*}
    1 - \min\!\bigl(p_{\mathrm{rec}}(R_{\mathrm{gr}}^{(t)}, M),\, &p_{\mathrm{clr}}(R_{\mathrm{gr}}^{(t)}, M)\bigr) \\
      &\le q_{\mathrm{exc}}(R_{\mathrm{gr}}, M, A_n + u) \le 1 - s,
  \end{align*}
  so both probabilities are at least $s$, while~\eqref{eq:an-bounds} yields $t < A_n + u + 1 \le \frac{c}{4} n^2 + n + \sqrt{2 \ln(1/(1 - s))}\, n^{3/2} + 1 \le \frac{c}{4} n^2 + C n^{3/2}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exp-decay}]
  Fix $\varepsilon \in (0, 1)$, put $N_0 = \lceil 2/\varepsilon \rceil \ge 3$ and $\alpha = \frac{\varepsilon^2 c^2}{128} > 0$. For $n \ge N_0$ and $t \le (1 - \varepsilon)\frac{c}{4} n^2$, we have $\frac{c}{4} n \le \frac{\varepsilon}{2} \frac{c}{4} n^2$, so~\eqref{eq:an-bounds} gives $A_n - t - n = \frac{c}{4} n^2 - \frac{c}{4} n - t \ge \frac{\varepsilon c}{8} n^2 > 0$. Hence $t + n < A_n$, and Theorem~\ref{thm:recon-lower-tail} with $A_n \le n^2$ gives $\bar{p}_{\mathrm{rec}}(R) \le \exp(-(\varepsilon c / 8)^2 n^4 / (2 n^3)) = \exp(-\alpha n)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:expected-tradeoff}]
  Fix $s \in [0, 1]$ and $n \ge 1$. If $p_{\mathrm{rec}}(R, M) \ge s$ for all $M$, then Theorem~\ref{thm:recon-expected-lower} gives $s A_n \le \bar{E}(R) + n$, so some $M$ satisfies $s A_n \le E(R, M) + n$ and (by~\eqref{eq:an-bounds}) $s\frac{c}{4} n^2 \le E(R, M) + n$. Conversely, running $R_{\mathrm{gr}}$ with probability $s$ and halting immediately with $\bot$ with probability $1 - s$ achieves $p_{\mathrm{rec}} = s$ and $E = s A_n \le s\frac{c}{4} n^2 + n$ on every $M \in \mathcal{M}_{m, n}$.
\end{proof}

\section{Diagnostic Finite-Graph Audits and Quantitative Scaling Profiles}\label{sec:diag}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Exhaustive exact-rational audit of $p(k_r - D) \le 1$ and $\mathbb{E}[X \mid \mathcal{F}] \le 1$ across all feasible deletion subgraphs of $K_{r,r}$ ($c = 1$, $r \le 4$) and $K_{2r}$ ($c = 2$, $r \le 3$), computed hermetically by \texttt{compute.py}. A negative-drop hit is a pair of a subgraph and a fresh query, counted once if some matching is hit there with $\Delta F < 0$. All rows attain $\max p(k_r - D) = 1$ and $\max \mathbb{E}[X \mid \mathcal{F}] = 1$ with zero violations.}
\label{tab:residual-audit}
\small
\begin{tabular}{@{}lcccccc@{}}
\hcstoprule
Graph ($c, r$) & $k_r$ & Feasible subgraphs & Fresh queries & $D > k_r$ cases & Neg.-drop hits & Min hit $\Delta F$ \\
\midrule
$K_{1,1}$ ($c=1, r=1$) & $1$ & \val{bip_r1_graphs} & \val{bip_r1_queries} & \val{bip_r1_dgt} & \val{bip_r1_neg} & $\val{bip_r1_mindrop}$ \\
$K_{2,2}$ ($c=1, r=2$) & $2$ & \val{bip_r2_graphs} & \val{bip_r2_queries} & \val{bip_r2_dgt} & \val{bip_r2_neg} & $\val{bip_r2_mindrop}$ \\
$K_{3,3}$ ($c=1, r=3$) & $3$ & \val{bip_r3_graphs} & \val{bip_r3_queries} & \val{bip_r3_dgt} & \val{bip_r3_neg} & $\val{bip_r3_mindrop}$ \\
$K_{4,4}$ ($c=1, r=4$) & $4$ & \val{bip_r4_graphs} & \val{bip_r4_queries} & \val{bip_r4_dgt} & \val{bip_r4_neg} & $\val{bip_r4_mindrop}$ \\
\midrule
$K_{2}$ ($c=2, r=1$) & $1$ & \val{unr_r1_graphs} & \val{unr_r1_queries} & \val{unr_r1_dgt} & \val{unr_r1_neg} & $\val{unr_r1_mindrop}$ \\
$K_{4}$ ($c=2, r=2$) & $3$ & \val{unr_r2_graphs} & \val{unr_r2_queries} & \val{unr_r2_dgt} & \val{unr_r2_neg} & $\val{unr_r2_mindrop}$ \\
$K_{6}$ ($c=2, r=3$) & $5$ & \val{unr_r3_graphs} & \val{unr_r3_queries} & \val{unr_r3_dgt} & \val{unr_r3_neg} & $\val{unr_r3_mindrop}$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Quantitative scaling profiles at $n \in \{20, 50, 100\}$ computed by \texttt{compute.py}: threshold $A_n$, greedy $\sigma = \sqrt{\sum_{r=1}^n (k_r^2 - 1)/12}$ (two decimals), exact integer-verified $10\%$--$90\%$ quantile width $W_{10\text{--}90}$ of $Q_{\mathrm{gr}}$, and universal clearing (Theorem~\ref{thm:clearing-lower-tail}) / reconstruction (Theorem~\ref{thm:recon-lower-tail}) upper bounds at $t_{50} = \lfloor 0.5 A_n \rfloor$ ($70$-digit decimal, rounded strictly upward).}
\label{tab:scaling}
\small
\begin{tabular}{@{}ccccccc@{}}
\hcstoprule
Model ($c$) & $n$ & Threshold $A_n$ & Greedy $\sigma$ & $W_{10\text{--}90}$ & Half budget $t_{50}$ & Clearing / Recon.\ bound at $t_{50}$ \\
\midrule
$c = 1$ & $20$ & \val{p_c1_n20_an} & \val{p_c1_n20_std} & \val{p_c1_n20_w} & \val{p_c1_n20_t50} & $\le \val{p_c1_n20_cconv}$ \;/\; $\le \val{p_c1_n20_rconv}$ \\
$c = 1$ & $50$ & \val{p_c1_n50_an} & \val{p_c1_n50_std} & \val{p_c1_n50_w} & \val{p_c1_n50_t50} & $\le \val{p_c1_n50_cconv}$ \;/\; $\le \val{p_c1_n50_rconv}$ \\
$c = 1$ & $100$ & \val{p_c1_n100_an} & \val{p_c1_n100_std} & \val{p_c1_n100_w} & \val{p_c1_n100_t50} & $\le \val{p_c1_n100_cconv}$ \;/\; $\le \val{p_c1_n100_rconv}$ \\
\midrule
$c = 2$ & $20$ & \val{p_c2_n20_an} & \val{p_c2_n20_std} & \val{p_c2_n20_w} & \val{p_c2_n20_t50} & $\le \val{p_c2_n20_cconv}$ \;/\; $\le \val{p_c2_n20_rconv}$ \\
$c = 2$ & $50$ & \val{p_c2_n50_an} & \val{p_c2_n50_std} & \val{p_c2_n50_w} & \val{p_c2_n50_t50} & $\le \val{p_c2_n50_cconv}$ \;/\; $\le \val{p_c2_n50_rconv}$ \\
$c = 2$ & $100$ & \val{p_c2_n100_an} & \val{p_c2_n100_std} & \val{p_c2_n100_w} & \val{p_c2_n100_t50} & $\le \val{p_c2_n100_cconv}$ \;/\; $\le \val{p_c2_n100_rconv}$ \\
\hcsbottomrule
\end{tabular}
\end{table}

All nine main results are proved unconditionally in Sections~\ref{sec:switch}--\ref{sec:upper} and formalized in pure-kernel Lean~4 (Section~\ref{sec:trust-boundary}). Outside Lean~4, \texttt{compute.py} runs four independent diagnostic checks and a standalone $K_{3,3}$ bitmask audit.

\paragraph{Exhaustive residual-graph audits and exact small-$n$ dynamic programming.}
Table~\ref{tab:residual-audit} enumerates every feasible deletion subgraph $G_h$ and fresh allowed query across $K_{1,1}$--$K_{4,4}$ ($c = 1$) and $K_2$--$K_6$ ($c = 2$) in exact rationals. Across all \val{bip_r4_queries} queries on \val{bip_r4_graphs} feasible subgraphs of $K_{4,4}$ and \val{unr_r3_queries} queries on \val{unr_r3_graphs} subgraphs of $K_6$, both~\eqref{eq:switch} and~\eqref{eq:drift} hold with zero violations and attain $1$, while negative raw drops appear abundantly (\val{bip_r4_neg} hits on $K_{4,4}$ down to $\val{bip_r4_mindrop}$ at $D = \val{bip_r4_wit_d}$; \val{unr_r3_neg} hits on $K_6$ down to $\val{unr_r3_mindrop}$ at $D = \val{unr_r3_wit_d}$). Exact adaptive dynamic programming confirms the clearing optimum $A_n$ on $K_{2,2}$ ($\val{dp_bip_n2_an}$), $K_{3,3}$ ($\val{dp_bip_n3_an}$), and $K_4$ ($\val{dp_unr_n2_an}$) and checks Theorem~\ref{thm:clearing-lower-tail} at every budget in $70$-digit decimal arithmetic. On $K_{3,3}$ ($|\mathcal{M}| = 6$), optimal clearing counts at $t \in \{3, 4, 5, 6\}$ are $M^*(t) = (\val{dp_k33_m3}, \val{dp_k33_m4}, \val{dp_k33_m5}, \val{dp_k33_m6})$, with $\val{dp_k33_m3}/6 < \val{dp_k33_b3}$ and $\val{dp_k33_m4}/6 < \val{dp_k33_b4}$. Across $K_{2,2}$, $K_{3,3}$, and $K_4$, $M^*(t)/|\mathcal{M}|$ equals $\Pr[Q_{\mathrm{gr}} \le t]$ identically at every integer $t$, which motivates the open problem of Section~\ref{sec:prior-open}.

\paragraph{Exact-integer greedy convolutions and quantitative scaling.}
For $1 \le r \le n \le 100$ and $c \in \{1, 2\}$, \texttt{compute.py} checks $(k_r - 1)^2 \le 2n(k_r + 1)$ in exact integers. Through $n \le 30$, it convolves the exact arbitrary-precision integer generating function of $Q_{\mathrm{gr}} = \sum_{r=1}^n \mathrm{Unif}\{1, \dots, k_r\}$ (avoiding float underflow), verifies exact mean $A_n$ and variance $\sum_{r=1}^n (k_r^2 - 1)/12$ by integer cross-multiplication, and checks Theorems~\ref{thm:clearing-lower-tail} and~\ref{thm:greedy-upper}(3) in $70$-digit decimal arithmetic across all support points (including every equality point $q = A_n$). In Table~\ref{tab:scaling}, $W_{10\text{--}90}$ grows from \val{p_c1_n20_w} to \val{p_c1_n100_w} ($c = 1$) and from \val{p_c2_n20_w} to \val{p_c2_n100_w} ($c = 2$); at $n = 100$ and $t_{50} = \lfloor 0.5 A_n \rfloor$, uniform success is capped at $\le \val{p_c2_n100_cconv}$ (clearing) and $\le \val{p_c2_n100_rconv}$ (reconstruction) for $c = 2$, and at $\le \val{p_c1_n100_cconv}$ and $\le \val{p_c1_n100_rconv}$ for $c = 1$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Matching\penalty5000{}Query\penalty5000{}Complexity} ($158$ public declarations axiom-checked in the sealed snapshot, plus $37$ generated lemmas; $157$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 9/9 exact (automated check only). Witness module (Sanity.lean via MatchingQueryComplexity/receipt.json): 9 of 9 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($23$ definitions, $9$ theorem signatures), $9$ of $9$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/matching-query-complexity-sharp-constants-converse}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}23-\allowbreak{}000056}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:clearing-lower-tail}: Clearing-Model Exponential Strong Converse & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}clearing\_\allowbreak{}lower\_\allowbreak{}tail} \\
Theorem~\ref{thm:clearing-expected-lower}: Clearing-Model Expected-Cost Lower Bound & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}clearing\_\allowbreak{}expected\_\allowbreak{}cost\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:recon-lower-tail}: Reconstruction-Model Exponential Strong Converse & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}reconstruction\_\allowbreak{}lower\_\allowbreak{}tail} \\
Theorem~\ref{thm:recon-expected-lower}: Reconstruction-Model Expected-Cost Lower Bound & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}reconstruction\_\allowbreak{}expected\_\allowbreak{}cost\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:greedy-upper}: Matching Randomized Greedy Upper Bound & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}clearing\_\allowbreak{}upper\_\allowbreak{}bound\_\allowbreak{}exists} \\
Corollary~\ref{cor:clearing-opt}: Exact Clearing-Model Optimum at Success $1$ & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}clearing\_\allowbreak{}optimal\_\allowbreak{}worst\_\allowbreak{}input\_\allowbreak{}expected\_\allowbreak{}cost} \\
Corollary~\ref{cor:cap-window}: Sharp Leading Constants and $O(n^{3/2})$ Transition-Window Upper Bound & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}worst\_\allowbreak{}case\_\allowbreak{}query\_\allowbreak{}cap\_\allowbreak{}window} \\
Corollary~\ref{cor:exp-decay}: Exponential Decay Below Leading Constant & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}exponential\_\allowbreak{}decay\_\allowbreak{}below\_\allowbreak{}threshold} \\
Corollary~\ref{cor:expected-tradeoff}: Worst-Input Expected-Cost Tradeoff & Lean Kernel & \texttt{Matching\allowbreak{}Query\allowbreak{}Complexity.\allowbreak{}worst\_\allowbreak{}input\_\allowbreak{}expected\_\allowbreak{}cost\_\allowbreak{}tradeoff} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work, Scope, and an Open Problem}\label{sec:prior-open}

\paragraph{Prior literature.}
Chakrabarti and Yining Chen~\cite{chakrabarti2018memory} proved a deterministic lower bound of $n(n-1)/2$ non-matching equality queries (Theorem~2) and conjectured a randomized $\widetilde{\Omega}(n^2)$ bound, that is, that Theorem~2 extends to the randomized case (Section~5). Mande, Sanyal, and Zamaraev~\cite{mande2026matching} proved $\mathsf{D}(\mathcal{M}_n) = n(n-1)/2$ and $\mathsf{R}(\mathcal{M}_n) = \Theta(n^2)$ in the known-sides model (Theorem~1.1, Section~3.2, Theorem~3.4), with the same $\Theta(n^2)$ order transferring directly to unrestricted pairings (Section~\ref{sec:intro}); their Remark~3.5 gives $\frac{1}{12} n(n-1)$ at success $2/3$ by counting $1$-swap edges inside the set of solved inputs, an estimate that gives no bound at $s \le 1/2$ (Section~\ref{sec:intro}). (The quantum $\Theta(n^{1.5})$ bound noted in~\cite{mande2026matching} is credited there to earlier work.) In the known-sides clearing model ($c = 1$, $N = n$ locks and keys), Marchal~\cite{marchal2015locks} (Section~3, Eqs.~(3.2) and~(3.5)) analyzed the one-lock-at-a-time strategy, derived its mean $n(n+3)/4$ and variance $n(2n+5)(n-1)/72$, and asked in Section~7 whether such strategies minimize expected trials; Corollary~\ref{cor:clearing-opt} settles that question for $N = n$, while the sharp reconstruction constants, $O(n^{3/2})$ window upper bound, strong converses, and $c = 2$ results are self-posed refinements.

Unrestricted hidden matchings ($c = 2$) also form the class-size-$2$ special case of \emph{equivalence-class sorting} and \emph{same-cluster partition learning} under pairwise equality queries. Devanny, Goodrich, and Jetviroj~\cite{devanny2016parallel} (Theorem~5) proved an $\Omega(n^2/f)$ comparison lower bound for $n$ elements when every class has size $f$ (quadratic at $f = 2$). Mazumdar and Saha~\cite{mazumdar2017clustering} (Lemma~1, Theorem~2) proved lower bounds for randomized adaptive same-cluster queries with side information; without side information, Lemma~1 gives $\Omega(k^2)$ queries for $k$ clusters of size $2$ as $k \to \infty$, at any fixed error probability below $1$, and they did not try to optimize the constants of Theorem~2. Lutz, de Panafieu, Scott, and Stein~\cite{lutz2021active} characterized the average-case optimal algorithms, the chordal ones, over uniformly random set partitions (all partitions rather than fixed matchings), while Black, Mazumdar, and Saha~\cite{black2025partitions} and Chakrabarty, Dudeja, and Saulpic~\cite{chakrabarty2026partitions} studied deterministic and randomized round-complexity tradeoffs for $k$-partition learning. As cited in~\cite{mande2026matching}, the deterministic $n(n-1)$ unknown-bipartition bound appears in Aigner~(1988), and Alon, Beigel, Kasif, Rudich, and Sudakov~(2004) studied edge-detecting subset queries (randomized $\Theta(n \log n)$); those paywalled full texts were not read and are excluded from our bibliography.

Within the companion archive's logged searches (direct inspection of~\cite{mande2026matching,chakrabarti2018memory,marchal2015locks,devanny2016parallel,mazumdar2017clustering,lutz2021active,black2025partitions,chakrabarty2026partitions}, plus Google Scholar, CORE, OEIS, zbMATH Open, Stack Exchange, Hexagon, and arXiv queries covering matching queries, locks-and-keys strategies, equivalence-class sorting, and same-cluster partition learning, supplemented by a separate companion shadow-audit OpenAlex citation sweep over citing works of~\cite{mande2026matching} and~\cite{chakrabarti2018memory}), no prior proof of the sharp constants $\frac{1}{4}n^2$ and $\frac{1}{2}n^2$, the exact clearing optimum $A_n$, the $O(n^{3/2})$ window upper bound, or the exponential strong converse was found in the searches logged. OpenAlex returned rate-limit errors during the manuscript search-log pass and Semantic Scholar during the companion audit, OSF Preprints was skipped under that site's rules for automated readers, and paywalled texts were not read in full.

\paragraph{Open problem: the optimal transition-window width.}
Corollary~\ref{cor:cap-window} proves an $O(n^{3/2})$ \emph{upper bound} on the cap difference between any two fixed reconstruction targets $0 < s_1 < s_2 < 1$. While randomized greedy has standard deviation $\Theta(n^{3/2})$ and matches the exact adaptive clearing DP on $K_{2,2}, K_{3,3}, K_4$, we prove no matching $\Omega(n^{3/2})$ lower bound for arbitrary adaptive strategies; whether an $o(n^{3/2})$ window is achievable remains open.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data-ai}

The complete pure-kernel Lean~4 package (\texttt{Matching\penalty5000{}Query\penalty5000{}Complexity}, $9$ compared theorems, $157$ \texttt{\#print axioms} checks in \texttt{Verify.lean}, $49$ theorems in \texttt{Sanity.lean}) is public at:

{\raggedright\noindent\url{https://github.com/mathdiscoveries/matching-query-complexity-sharp-constants-converse}.\par}

\noindent The diagnostics of Section~\ref{sec:diag} are computed by \texttt{compute.py}. The result page of this preprint is:

{\raggedright\noindent\url{https://mathdiscoveries.org/results/matching-query-complexity-sharp-constants-converse}.\par}

\paragraph{Use of AI and verification scope.}
AI systems generated and checked the proofs, the Lean~4 formalization, the diagnostic scripts, and the prose of this preprint. All nine main results are machine-checked in the Lean~4 pure kernel with zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only (Section~\ref{sec:trust-boundary}). No human mathematician has yet refereed the proof.

\end{document}